\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage{needspace}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={Uniform congruence gaps for continued fraction semigroups},
pdfauthor={Ziming Wang},
pdfsubject={Congruence counting for continued fractions and arithmetic applications},
pdfkeywords={Continued fractions, congruence counting, transfer operators, spectral gaps, squarefree sieve, reciprocal geodesics}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}

\newcommand{\N}{\mathbb N}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\PSL}{\mathrm{PSL}_2}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\LL}{\mathcal L}

\newcommand{\op}{\mathrm{op}}
\newcommand{\Sa}{\mathfrak S}
\newcommand{\DD}{\mathcal D}

\begin{document}
\title{\bfseries\Large Uniform congruence gaps for continued fraction semigroups%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 11A55. Secondary 11N36, 11K50, 37C30, 37D40.\endgraf
\textit{Key words and phrases.}\ Continued fractions, congruence counting, transfer operators,
spectral gaps, squarefree sieve, reciprocal geodesics.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
For continued fractions with digits in $\{1,\ldots,A\}$, we prove a congruence
counting estimate with a power saving independent of $A\ge2$ and the modulus.
This answers the question of Bourgain and Kontorovich \cite[p.~1339]{BK2}.
More generally, fix a finite alphabet $\B$ with at least two digits. All finite
extensions of $\B$ have a common gap at every congruence level if and only if
the limit set of $\B$ has Hausdorff dimension greater than $1/2$ and the digit
differences in $\B$ have greatest common divisor one. We treat both Frobenius
norm and trace cutoffs.
Applications include a simultaneous squarefree sieve in dimension close to one,
a count of primitive reciprocal classes and a conditional Poisson law for large digits.
}
\end{minipage}
\end{center}

\begingroup
\fontsize{10pt}{11pt}\selectfont
\makeatletter
\renewcommand*\l@section[2]{%
\addpenalty{-\@highpenalty}\vskip 4pt\relax
\begingroup\bfseries\@dottedtocline{1}{0pt}{1.5em}{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup
\Needspace{10\baselineskip}

\section{Introduction}
\subsection{Background and motivation}

Allowing more digits in a continued fraction increases the dimension of the
limit set. To exploit this increase in a sieve, one also needs to control
the error in counting the corresponding matrices in residue classes.
How does the exponent in that error depend on the allowed digits?

Let $\A$ be a finite set of positive integers with at least two elements.
For $a\in\A$ define
$$
 g_a=\begin{pmatrix}0&1\\1&a\end{pmatrix},\quad
 h_a(x)=\frac1{a+x}\quad (x\in I=[0,1]).
$$
For a word $v=a_1\cdots a_l$ write $g_v=g_{a_1}\cdots g_{a_l}$ and
$h_v=h_{a_1}\circ\cdots\circ h_{a_l}$. The matrices $g_v$ for nonempty
words of even length have determinant one and form a semigroup
$\Gamma_\A\subset\SL(\Z)$. Let $K_\A$ be the set of infinite continued
fractions with integer part zero and digits in $\A$, and let
$\delta_\A=\dim_H K_\A$.

For the initial segments $\A=\{1,\ldots,A\}$, Bourgain and Kontorovich
\cite[pp.~1338--1339, (1.28)--(1.31)]{BK2} discussed an error of the form
$q^C X^{2\delta_\A-\Theta}$ for the number of matrices in a given residue
class modulo $q$ and a Frobenius ball of radius $X$. They presented this
estimate as a heuristic and asked whether the gap $\Theta$ could stay
bounded away from zero as $A$ increases. Their sieve compares the exponent
of distribution with $1-\delta_\A$. Although $\delta_\A$ tends to one,
a saving that deteriorates with $A$ may be too small for this comparison.
Their matrices are conjugate to ours by the permutation matrix interchanging
the two coordinates. This preserves both the Frobenius norm and the trace.

For a fixed alphabet, Magee, Oh and Winter \cite[Theorems~1, 2 and~4]{MOW},
with the appendix by Bourgain, Kontorovich and Magee, proved a counting
estimate with a power saving and a polynomial factor in $q$, for moduli
coprime to a fixed integer. Their high-frequency estimates accommodate
locally constant unitary twists. We use the cancellation mechanism of
Dolgopyat \cite{Dol} and Naud \cite{Naud}. For a probabilistic approach to
spectral gaps for self-conformal systems with overlaps, see Baker and
Sahlsten \cite{BS}.

Uniformity in the alphabet raises two separate issues. At low frequencies
we must find a single finite set of matrix differences that gives expansion
at every level. The greatest common divisor of the digit differences enters
here, as it does in Kadyrov's description of congruence images \cite{Kad}.
At high frequencies the difficulty is geometric. Adjoining a single large
digit $M$ to $\{1,2\}$ creates a branch of length $1/(M(M+1))$ at
distance comparable to one from the other two branches. A ball of radius
$1/(10M)$ centered on this branch meets no other first-generation cylinder
for large $M$. A lower mass bound at that scale need not be uniform in $M$.
We instead stop a word when its denominator reaches the scale set by the
frequency. The conditional tail of the last jump controls how often the
word passes that scale by too large a factor.

\subsection{Main results}

We consider the two size functions
$$
 R_F(g)=\|g\|_F=(\tr(g^t g))^{1/2},\quad R_T(g)=\tr g.
$$
Let $G_q=\SL(\Z/q\Z)$ for $q\ge1$, with $G_1$ trivial. If $\pi$ is a
unitary representation of $G_q$ on a finite-dimensional Hilbert space $V$,
we write $\pi(g)$ for the action of the reduction of $g$ and $\Pi$ for
the orthogonal projection onto $V^{G_q}$. Define the transfer operator
on $C^1(I,V)$ by
\begin{equation}\label{eq:transfer}
 \LL_{s,\pi} f(x)=\sum_{a,b\in\A} |h_{ab}'(x)|^s
                 \pi(g_{ab}^{-1}) f(h_{ab}x).
\end{equation}
The inverse in the twist ensures that the term indexed by $v$ in an
iterate carries $\pi(g_v^{-1})$ at the point $h_v x$.

\begin{theorem}\label{thm:criterion}
Fix a finite set $\B\subset\N$ with at least two elements. The following
conditions are equivalent.
\begin{enumerate}
\item $\delta_\B>1/2$ and $\gcd\{a-b:a,b\in\B\}=1$.
\item There is an $\epsilon>0$ such that for every finite $\A\supseteq\B$,
every $q\ge1$ and every $\pi$ as above, the resolvent
$(1-\LL_{s,\pi})^{-1}$ is holomorphic in $\Re s>\delta_\A-\epsilon$
except for a simple pole at $s=\delta_\A$ on the invariant subspace
when this subspace is nonzero. On its orthogonal complement the resolvent
is holomorphic throughout this region.
\item There are $\eta>0$ and $C<\infty$ such that for every finite
$\A\supseteq\B$, every $q\ge1$, every $\pi$ as above and every $X\ge2$,
\begin{equation}\label{eq:count}
 \left\|\sum_{\substack{g\in\Gamma_\A\\ R(g)\le X}}\pi(g^{-1})
        - c_{\A,R} X^{2\delta_\A}\Pi\right\|_{\op}
 \le C X^{2\delta_\A-\eta}
\end{equation}
for $R=R_F$, with $c_{\A,R}>0$ depending only on $\A$ and $R$.
\end{enumerate}
The equivalence also holds with $R_T$ in place of $R_F$ in \textup{(iii)}.
Under \textup{(i)}, the constants $c_{\A,R}$ are bounded above and away
from zero in terms of $\B$ alone. On a smaller strip, outside a fixed disk
about $\delta_\A$, the resolvent satisfies a uniform polynomial bound in
$1+|\Im s|$.
\end{theorem}

The quantifier over extensions is essential. For instance, the alphabet
$\B=\{2,3\}$ satisfies the gcd condition, but $\delta_\B<1/2$. Indeed,
at $s=1/2$ the sum of the two one-digit weights is at most $1/2+1/3<1$.
The pressure characterization in Section~\ref{sec:real} gives the strict
inequality. More generally, when $\delta_\B\le1/2$, adjoining a suitably
chosen block of distant digits produces nonreal poles whose distance from
the new critical line tends to zero. This argument does not preclude a
gap for a single fixed alphabet.

\begin{corollary}\label{cor:BK}
Let $A\ge2$, $\A=\{1,\ldots,A\}$ and $q\ge1$. Uniformly in
$\omega\in G_q$ and $X\ge2$,
$$
 \#\{g\in\Gamma_\A:R_F(g)\le X,\ g\equiv\omega\bmod q\}
 =\frac{\#\{g\in\Gamma_\A:R_F(g)\le X\}}{|G_q|}
      +O(X^{2\delta_\A-\eta})
$$
for an absolute $\eta>0$ and an absolute implied constant. The same
error bound holds in $\ell^2(G_q)$ with counting measure for the vector
of discrepancies indexed by $\omega$.
\end{corollary}

To prove the corollary, take $\B=\{1,2\}$. The finite calculation in
Section~\ref{sec:real} gives $\delta_\B>1/2$. In the regular representation
on $\ell^2(G_q)$, apply \eqref{eq:count} to
$\ind_{\{e\}}-|G_q|^{-1}\ind$, where $e$ is the identity and $\ind$ is
the constant function one. This vector has norm at most one and zero
invariant projection. The resulting sum is the discrepancy vector up to
inversion, which permutes its entries. The bound for each class follows
from the $\ell^2$ bound.

In particular, the exponent need not deteriorate with $A$. We make no
assertion about its optimal value. Even the individual estimates give,
on summing absolute errors over arbitrary subsets of classes at each
$q\le X^{\eta/5}$, a total error at most
$$
 C X^{2\delta_\A-\eta}\sum_{q\le X^{\eta/5}}q^3
 \ll X^{2\delta_\A-\eta/5},
$$
since $|G_q|\le q^3$.

The arithmetic applications concern the discriminants
$$
 D_1(g)=(\tr g)^2-4,\quad D_2(g)=(\tr(g^t g))^2-4,
$$
studied separately in \cite{BK2,BK3}. When $\delta_\A$ is sufficiently
close to one we can impose squarefreeness of $D_1D_2$, which in particular
forces the two discriminants to be coprime. We also count primitive
reciprocal classes of trace at most $X$. Their main term is
$2c_{\A,F}X^{\delta_\A}$, where $c_{\A,F}=c_{\A,R_F}$.
For unrestricted digits we obtain the first correction to the joint
Poisson law for counts of digits of order $\log X$, conditional on a
congruence class and a squarefreeness condition.

\subsection{Organization}
Section~\ref{sec:real} normalizes the transfer operator and treats small
frequencies. Section~\ref{sec:high} proves the high-frequency estimate by
stopping at a prescribed denominator scale. Section~\ref{sec:hard} passes
from the resolvent to both sharp counts, and Section~\ref{sec:necessary}
proves necessity. We apply the estimates to squarefree discriminants
in Section~\ref{sec:sieve}, to primitive and reciprocal classes in
Section~\ref{sec:classes}, and to large digits in Section~\ref{sec:digits}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item For $g_v=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
write $d_v=d$, $x_v=b/d$, $y_v=c/d$ and $J_v=h_v I$. The length $|v|$
counts digits. For an even word, $n(v)=|v|/2$ counts pairs.
\item We write $D_v(x)=|h_v'(x)|=(cx+d)^{-2}$. Its argument distinguishes
this derivative from the two discriminants.
\item We write $U\sim V$ when both $U\ll V$ and $V\ll U$. Uniform
constants may depend on the fixed base $\B$. For endomorphisms we
measure all error terms in operator norm.
\end{itemize}

\section{Normalization and small frequencies}\label{sec:real}
\subsection{Weights and the real root}

Assume condition (i) of Theorem~\ref{thm:criterion}. To treat the
counting problem and its applications together, we allow digit weights
$0\le w_a\le1$ of finite support $\A$, with $w_a=1$ for $a\in\B$.
Let $w(v)$ be the product of the weights of the digits in $v$.
We retain the notation $\LL_{s,\pi}$ for \eqref{eq:transfer} with each
summand multiplied by $w(ab)$. In the scalar case the operator
$\LL_s$ is the square of the one-digit operator
$$
 T_s f(x)=\sum_{a\ge1}w_a(a+x)^{-2s} f(1/(a+x)),
 \quad \LL_s=T_s^2 .
$$
In the weighted version of \eqref{eq:count} each word contributes with
weight $w(v)$, and a real root $\delta$ defined below replaces
$\delta_\A$.

For a word $v$ the entries of $g_v$ satisfy $0\le b,c\le d$.
In particular $|(\log D_v)'|,|(\log D_v)''|\le2$ and
$\sup D_v/\inf D_v\le4$. Multiplication of the matrices gives
\begin{equation}\label{eq:concat}
 d_v d_{v'}\le d_{vv'}\le2d_v d_{v'},\quad
 d_v\ge2^n,\quad D_v\le4^{-n}\quad (|v|=2n),
\end{equation}
where the bounds for $d_{vv'}$ hold for arbitrary word lengths and
the other two follow from $d_{ab}=1+ab\ge2$. The matrix determines
the word uniquely. Indeed, the intervals associated with distinct
children have disjoint interiors, and each proper descendant has a
strictly smaller interval.

For $0\le s\le1$ consider the map $f\mapsto\LL_s f/(\LL_s f)(0)$ on
the positive functions with $f(0)=1$ and $\operatorname{Lip}(\log f)\le4$.
This set is convex, since the defining inequalities
$f(x)\le e^{4|x-y|}f(y)$ are linear, and compact in $C(I)$ by
equicontinuity and the bounds $e^{-4}\le f\le e^4$. By
\eqref{eq:concat} each positive summand has logarithmic Lipschitz
constant at most $2+4/4$, and the sum inherits this bound.
Schauder's theorem gives a positive eigenfunction. Comparing it with
the constant function one yields, for its eigenvalue $\lambda(s)$,
$$
 e^{-8}\lambda(s)^n\le\LL_s^n1(x)\le e^8\lambda(s)^n.
$$
Taking $n$th roots determines $\lambda(s)$ uniquely. The same
comparison at $t>s$ gives $\lambda(t)\le4^{s-t}\lambda(s)$, and the
positive minimum of $D_{ab}$ over the fixed finite alphabet gives
continuity. At $s=0$ the eigenvalue exceeds one since $\B$ has at
least two elements. At $s=1$ take $H_\infty(x)=(1+x)^{-1}$ and
$A=\max\A$. Adding missing weights up to $A$ gives
$$
 T_1H_\infty(x)\le\sum_{a=1}^A\frac1{(a+x)(a+1+x)}
 =H_\infty(x)\left(1-\frac{1+x}{A+1+x}\right).
$$
The last factor is uniformly less than one for fixed $A$, so
$\lambda(1)<1$. There is a unique $\delta$ with $\lambda(\delta)=1$.
If every weight through $A$ is one, equality holds in the preceding
comparison. Iterating the lower bound and applying the estimate for
$\lambda(t)$ at $t=1$ and $s=\delta$, we obtain
$$
 (1-2/(A+1))^2\le\lambda(1)\le 4^{\delta-1},
 \quad 1-\delta\ll A^{-1}.
$$

At $s=\delta$ the functions $\LL_\delta^n1$ are uniformly bounded
above and away from zero. The bounds on the derivatives of $\log D_v$ give
uniform bounds for the first two derivatives of $\LL_\delta^n1$.
Their Ces\`aro averages therefore have a subsequence converging in
$C^1$. Applying $\LL_\delta-1$ to the averages gives a telescoping
difference tending to zero in $C^1$. After normalization the limit $H$
satisfies $\LL_\delta H=H$, $H(0)=1$ and
$\|H\|_{C^1}+\|1/H\|_{C^1}\ll1$. For $|v|=2n$ set
$$
 p_v(x)=w(v)D_v(x)^\delta H(h_v x)/H(x),\quad
 P_{z,\pi}=H^{-1}\LL_{\delta+z,\pi}H .
$$
The eigenfunction equation and the bound for $(\log D_v)'$ give
\begin{equation}\label{eq:P}
 P_{z,\pi}^n f(x)=\sum_{|v|=2n}p_v(x) D_v(x)^z
             \pi(g_v^{-1}) f(h_v x),\quad
 \sum_{|v|=2n}p_v=1,\quad |p_v'|\le C p_v .
\end{equation}
Let $P=P_{0,1}$, where $1$ denotes the trivial representation.
Since $P1=1$ and $P$ acts continuously on $C(I)$, weak limits of
Ces\`aro averages of the iterates of $P^*$ on a probability measure
give a stationary probability $\nu$. For every $n$ the union of
the cylinders of length $2n$ has full measure by \eqref{eq:P}.
The intersection of these nested unions is $K_\A$. All cylinder endpoints are
rational, whereas the infinite expansions are irrational. Thus for
each even word $v$, with $[v]=K_\A\cap J_v$, stationarity and bounded
distortion give
\begin{equation}\label{eq:gibbs}
 \nu([v])=\int p_v\,d\nu\sim p_v(x)\sim w(v)d_v^{-2\delta}.
\end{equation}
Let $T$ delete the first digit pair. On the limit set we have
$P((u\circ T)f)=uPf$. Integration against $\nu$ shows that $P$ is
dual to composition with $T$.

For zero-one weights the root is the Hausdorff dimension $\delta_\A$.
The covers by cylinders of length $2n$ give the upper bound, since
$\sum_{|v|=2n}|J_v|^\delta$ is bounded by \eqref{eq:gibbs} and
their maximal diameter tends to zero. For the lower bound, stop along
each infinite word at the first even cylinder of length less than $r$.
For fixed $\A$, distortion gives a positive lower bound for the
ratio of a child's length to its parent's. The stopped intervals have
disjoint interiors and lengths comparable to $r$, so a ball of radius
$r$ meets only $O_\A(1)$ of them. Its $\nu$-mass is $O_\A(r^\delta)$
by \eqref{eq:gibbs}, proving the lower bound. This identification
works for any fixed finite alphabet of at least two digits. Comparison
of the weighted iterates with those on $\B$ now gives
$\delta\ge\delta_\B>1/2$.

For the base $\B=\{1,2\}$ one can check the strict inequality directly.
Right multiplication by $g_1$ or $g_2$ sends the bottom row $(c,d)$
to $(d,c+d)$ or $(d,c+2d)$. Starting at $(0,1)$, perform six such
substitutions, keeping both choices with their multiplicities. The
sum of $1/(c+d)$ over the resulting rows lies between $1.068$ and
$1.069$. This sum equals $\min_{x\in I}(\LL_{1/2}^3 1)(x)$, since
every term attains its minimum at $x=1$. Iteration gives $\lambda(1/2)>1$.

The strict lower bound on $\delta$ allows a uniform loss in the
exponent. For some $\alpha>0$ depending only on $\B$ and every fixed
$n,j$ we have
\begin{equation}\label{eq:mom}
 \sup_x\sum_{|v|=2n}p_v(x)D_v(x)^{-\alpha}
                    (1+|\log D_v(x)|)^j\ll_{n,j}1 .
\end{equation}
Choose $2\alpha<\delta_\B-1/2$ and bound the logarithmic factor
by $C_jD_v^{-\alpha}$. Since $d_v\ge\prod_i a_i$, the resulting sum
is at most a constant times
$(\sum_{a\ge1} a^{-2(\delta_\B-2\alpha)})^{2n}$.
Together with \eqref{eq:P} this controls fixed iterates and their
parameter derivatives on $C^1$ locally uniformly near $z=0$.
For small real $u$, the case $n=1$ gives
$P_{u,1}1\le1+C|u|$. Positivity then gives
$\sum_{|v|=2n}p_vD_v^u\le\exp(Cn|u|)$ for every $n$.

\subsection{A fixed set of differences}

On $C^1(I,V)$ use the norm
$\max(\|f\|_\infty,D^{-1}\|f'\|_\infty)$. Suppose $\Pi=0$.
We show that some fixed power of $P_{0,\pi}$ contracts uniformly in
this norm. For $f$ in its unit ball, \eqref{eq:P} bounds the derivative
of $P_{0,\pi}^m f$ by $C+D4^{-m}$. Choose $D$ and then $m$ large
enough to make this less than $D/2$.

Suppose $\|P_{0,\pi}^m f(x)\|>1-\epsilon$ at a point $x$, and let
$v_0$ be the unit vector in the direction of this value.
Expanding the square and using $\|f\|_\infty\le1$ gives
\begin{equation}\label{eq:near}
 \sum_{|v|=2m}p_v(x)\|\pi(g_v^{-1})f(h_v x)-v_0\|^2\le2\epsilon .
\end{equation}
Fix a prefix of length $2m-2$ in $\B$ and vary the last pair $ab$
over $\B^2$. The corresponding weights are bounded below in terms of
$m,\B$ alone. For each such word multiply the difference in
\eqref{eq:near} by $\pi(g_{ab})$. The same inverse prefix matrix
then acts on every input, and all input points belong to the prefix
interval of length at most $4^{1-m}$. Hence the vectors
$\pi(g_{ab})v_0$ have pairwise distances at most
$C_m\sqrt\epsilon+D4^{1-m}$.

Let $U=I_2+E_{12}$ and $L=U^t$. Since $g_{ab}=L^aU^b$, for fixed
$a_0,b_0\in\B$ the differences $g_{a_0 b_0}^{-1}g_{ab}$ include
$U^{b-b_0}$ and $U^{-b_0}L^{a-a_0}U^{b_0}$. The gcd condition and
B\'ezout's identity give $U$ and $U^{-b_0}LU^{b_0}$, hence $L$.
Thus these differences generate $\SL(\Z)$. Their images generate
$G_q$ by elementary generation over the local rings and the Chinese
remainder theorem. The expansion theorem of Bourgain and Varj\'u
\cite[Theorem~1]{BV} applies to the fixed set of differences and
their inverses. Decomposing the regular representation, we see that
in every representation without invariants at least one difference
moves $v_0$ by a fixed positive distance. This contradicts
\eqref{eq:near} once we choose $m$ large and then $\epsilon$ small.

In the scalar case restrict $P$ to $\ker\nu$ and apply \eqref{eq:near}
without twists. For any $y$, replacing $h_v y$ by $h_v x$ costs at
most $D4^{-m}$. The comparison $p_v(y)\ll p_v(x)$ and Cauchy--Schwarz
give $|P^m f(y)-v_0|\le C\sqrt\epsilon+D4^{-m}$. Integrating in $y$
contradicts $\nu(P^m f)=0$. This proves the uniform contraction on
$\ker\nu$. For a fixed alphabet the scalar argument works
without either condition in (i).

\subsection{The scalar pole}
By \eqref{eq:mom}, when $\Pi=0$ the same power remains a contraction
in a uniform disk about $z=0$. In the scalar case use the decomposition
$\C\ind\oplus\ker\nu$. The lower diagonal block of $1-P_{z,1}$ has
a uniformly bounded inverse near zero. Both off-diagonal blocks
vanish at zero and are $O(|z|)$, so their contribution to the Schur
complement is quadratic. Differentiating its scalar entry gives
\begin{equation}\label{eq:schur}
 a_*z+O(|z|^2),\quad
 a_*=\int\sum_{|v|=2} p_v(-\log D_v)\,d\nu,\quad
 \log4\le a_*\le C.
\end{equation}
The lower bound follows from $D_{ab}\le1/4$, and the upper bound from
\eqref{eq:mom}. Block inversion now gives residue
$1\otimes\nu/a_*$ for $(1-P_{z,1})^{-1}$. After subtraction of this
pole the inverse is uniformly bounded on a smaller disk $|z|\le r_0$.
On the invariant component we may test the value and the derivative
against any unit vector, so the scalar bounds are independent of its
multiplicity. Conjugation by $H$ preserves the bounds up to a uniform
factor. For a fixed base of smaller dimension the scalar conclusions
still hold with constants depending on the base, since the sums over
its digits are finite.

\section{Oscillation on a sparse alphabet}\label{sec:high}
\subsection{Two branches and a positive envelope}

Write $z=u+it$, $B=1+|t|$ and $t_0=r_0/2$. For $|t|\ge t_0$ we have
$|t|\ge\kappa B$, where $\kappa=t_0/(1+t_0)$. We measure the derivative
at the scale of oscillation by using the norm
$\|f\|_B=\max(\|f\|_\infty,B^{-1}\|f'\|_\infty)$.

\begin{proposition}\label{prop:freq}
There are $\epsilon>0$, $0<\rho<1$ and $C<\infty$, depending only
on $\B$, such that for every twist, including the trivial one,
$$
 \|P_{u+it,\pi}^n f\|_B\ll B^C\rho^n\|f\|_B
 \quad(|u|\le\epsilon,\ |t|\ge t_0).
$$
\end{proposition}

We first find two branches whose relative phase forces cancellation
on one of two subintervals of a cylinder. A large digit may make the
cylinder too short for this argument. We will control how often this
can happen by following the denominators of a random word.

Let $F$ be a positive $C^1$ function satisfying
\begin{equation}\label{eq:cone}
 |F'|\le D B F,\quad \|f(x)\|\le F(x),\quad
 \|f'(x)\|\le D B F(x).
\end{equation}
Choose $D$ large compared with the uniform constants in \eqref{eq:P}.
For a fixed large $K$ let $m=\lceil K/\log4\rceil+1$ and group the
iterates into blocks of $m$ pairs. With $S=P^m(F^2)$, differentiation
and Cauchy--Schwarz give
$$
 |S'|\le(C+2DB4^{-m})S,\quad \|P_{it,\pi}^m f\|\le\sqrt S .
$$
Fix digits $i<j$ of $\B$, and choose $v_1,v_2$ with a common prefix
of $2m-1$ digits in $\B$ followed by $i,j$, respectively.
Each $p_{v_l}$ is bounded below by a positive constant depending only
on $m,\B$. If $r$ is the ratio of the left to the right entry in
the bottom row of the prefix matrix, then
\begin{equation}\label{eq:phase}
 |(\log D_{v_1}-\log D_{v_2})'|
 =\frac{2(j-i)}{(x+i+r)(x+j+r)},\quad 0\le r\le1.
\end{equation}
The derivative has constant sign, and its magnitude lies between
two constants $c_1,C_1>0$ independent of $m$. Separate the phase
from the normalized input by writing
$$
 Y_l(x)=\frac{\pi(g_{v_l}^{-1})f(h_{v_l}x)}{F(h_{v_l}x)},\quad
 Z_l(x)=D_{v_l}(x)^{it}Y_l(x).
$$
Unitarity gives $\|Y_l\|\le1$. Since the twist is constant on each
branch, the quotient rule and \eqref{eq:cone} give
$\|Y_l'\|\le2DB4^{-m}$.

Fix $C_2\ge100(1+C_1)$ and consider an even word $v$ satisfying
\begin{equation}\label{eq:good}
 e^{-K}/(C_2B)\le d_v^{-2}\le 4/(C_2B).
\end{equation}
The left endpoint $i/(i^2+1)$ of $J_{ii}$ is at least $1/(i+1)$,
whereas the right endpoint of $J_{jj}$ is less than $1/j$. Thus the
two intervals are separated by a fixed positive distance. Since
$d_v^{-2}/4\le D_v\le d_v^{-2}$, any $x\in J_{vii}$ and
$y\in J_{vjj}$ satisfy $c_K/B\le\Delta=|x-y|\le4/(C_2B)$.
By \eqref{eq:phase} the change $\Delta\phi$ of the relative phase
$t(\log D_{v_1}-\log D_{v_2})$ has magnitude between
$\kappa c_1 B\Delta$ and $1$.

Suppose $\|Y_2(x)\|\ge1/2$ and $\|Z_1-Z_2\|\le\gamma$ at both
$x$ and $y$. Multiply each difference by $D_{v_1}^{-it}$,
subtract, and use the derivative bounds for $Y_1,Y_2$. This gives
$$
 \tfrac12|1-e^{i\Delta\phi}|\le2\gamma+4D4^{-m}B\Delta .
$$
Choose $K$ large enough that $4D4^{-m}<\kappa c_1/10$.
Since $|1-e^{i\Delta\phi}|\ge2|\Delta\phi|/\pi$ and $B\Delta\ge c_K$,
the inequality is impossible for $\gamma>0$ sufficiently small in
terms of $K$. If instead $\|Y_2(x)\|<1/2$, then
$\Re\langle Z_1(x),Z_2(x)\rangle\le1/2$. Choose $\epsilon_K<1/2$
positive with $\sqrt{2\epsilon_K}\le\gamma$. On at least one of
$J_{vii},J_{vjj}$ we must have
$\Re\langle Z_1,Z_2\rangle\le1-\epsilon_K$ throughout. Otherwise we
could choose a point in each interval where the real part exceeds
$1-\epsilon_K$, forcing $\|Y_2(x)\|\ge1/2$ and
$\|Z_1-Z_2\|<\sqrt{2\epsilon_K}$ at the two points.

Choose a smooth function on the real line taking values in $[0,1]$,
equal to one on $(-\infty,1-\epsilon_K]$ and zero on
$[1-\epsilon_K/2,\infty)$. Its composition $\chi$ with
$\Re\langle Z_1,Z_2\rangle$ satisfies $|\chi'|\ll_K B$. This one
cutoff works for every $v$ satisfying \eqref{eq:good}.

Wherever $\chi>0$ there is a uniform gain
$\|P_{it,\pi}^m f\|\le(1-c_K')\sqrt S$ with $c_K'>0$.
To see this, write $F_v=F(h_v x)$. If either $F_{v_1}$ or $F_{v_2}$
is at most $\sqrt S/2$, its weight is bounded below and we use
$$
 \sqrt S-\sum p_v F_v=\frac{\sum p_v(F_v-\sqrt S)^2}{2\sqrt S}.
$$
If both exceed $\sqrt S/2$, expand the squared norm of the sum.
All terms are bounded above after taking real parts by the corresponding
terms of $(\sum p_vF_v)^2\le S$. The two cross terms from $v_1,v_2$
save at least $\epsilon_K p_{v_1}p_{v_2}S/4$, as required.

\subsection{Iterating the cutoff}

We now allow a small real part in $z$. By \eqref{eq:mom} and
Cauchy--Schwarz, for sufficiently small $|u|\le\epsilon$ we have
\begin{align*}
 \|(P_{u+it,\pi}^m-P_{it,\pi}^m)f\|
   &\le \left(\sum p_v|D_v^u-1|^2\right)^{1/2}\sqrt S
        \le C_m\epsilon\sqrt S,\\
 \|(P_{u+it,\pi}^m f)'\|
   &\le (C+D4^{-m})(1+C_m\epsilon)B\sqrt S .
\end{align*}
For the first bound use
$|D_v^u-1|\le |u||\log D_v|D_v^{-|u|}$.
For the second, differentiate \eqref{eq:P} and use
$\sum p_vD_v^{2u}\le1+O_m(\epsilon)$. In particular the constant $C$
in the derivative estimate is independent of $m$.

To preserve the gain when passing to the next block, set
$$
 F_+=(1+C_m\epsilon)(1-\tau\chi)\sqrt S .
$$
Once $D,K$ are fixed, choose $0<\tau<\min(1/10,c_K'/2)$ so that
$\tau\|\chi'\|_\infty/(1-\tau)\le DB/4$, and then take $\epsilon$
small enough that $C_m\epsilon\le c_K'/2$. Where $\chi>0$, the first bound
above gives $\|P_{u+it,\pi}^m f\|\le F_+$.
When $\chi=0$ this follows directly from Cauchy--Schwarz.
The derivative estimate gives the required bound in \eqref{eq:cone}, since
$C+D4^{-m}\le(1-\tau)D$ by the choices of $D,m$. Finally
$$
 |(\log F_+)'|\le\frac{\tau|\chi'|}{1-\tau}
                     +C/2+DB4^{-m}\le DB .
$$
Thus $(P_{u+it,\pi}^m f,F_+)$ satisfies \eqref{eq:cone}.
Starting with $\|f\|_B\le1$ and $F_0=1$, we obtain cutoffs $\chi_l$
and envelopes $F_l$ with
\begin{equation}\label{eq:envelope}
 F_l^2\le(1+C_m\epsilon)^2(1-\tau\chi_l)P^m F_{l-1}^2 .
\end{equation}
All the cutoffs are determined by the iterates before we sample a word.
In the integral of \eqref{eq:envelope}, moving $P^m$ to the other
factor composes that factor with $T^m$. Repeating this operation gives
\begin{equation}\label{eq:iterate}
 \int F_J^2\,d\nu\le(1+C_m\epsilon)^{2J}
  \E_\nu\prod_{l=1}^J(1-\tau\chi_l(T^{ml}x)).
\end{equation}
We estimate the product by stopping the sampled word at a scale
where the two-branch argument applies.

\subsection{Stopping at the frequency scale}
Let $\mathcal F_n$ record the first $n$ digit pairs under $\nu$, and
write $L_n=2\log d_v$ for that prefix, $L_0=0$ and $Z_n^*=L_n-L_{n-1}$.
By \eqref{eq:concat} and \eqref{eq:gibbs} the conditional probability
of the next pair $ab$ given any prefix of positive mass is
$\ll(ab)^{-2\delta_\B}$. The conditional probabilities of $ii$ and
$jj$ are both at least a fixed $p_0>0$, since these digits belong
to $\B$. For some $c>0$ we have
\begin{equation}\label{eq:expmoment}
 \log4\le Z_n^*\le2\log(2(1+ab)),\quad
 \E(e^{c Z_n^*}\mid\mathcal F_{n-1})\le C .
\end{equation}
Indeed $d_{ab}=1+ab$ gives the bounds for each jump. The exponential
moment follows by summing the conditional bound with
$0<c<\delta_\B-1/2$.

For $1\le l\le J$ let $n_l$ be the first time the increase in $L_n$
after $ml$ pairs reaches $\log(C_2B)$. More precisely,
$$
 n_l=\min\{n:L_n\ge L_{ml}+\log(C_2B)\},\quad
 ml<n_l\le ml+R,\quad R=\lceil\log_4(C_2B)\rceil .
$$
Call $l$ good when $Z_{n_l}^*\le K$. In that case the word $v$ from
pair $ml+1$ through $n_l$ satisfies
$$
 C_2B\le \exp(L_{n_l}-L_{ml})\le e^K C_2B,\quad
 d_v^2\le\exp(L_{n_l}-L_{ml})\le4d_v^2
$$
by the stopping rule and \eqref{eq:concat}. This is \eqref{eq:good}.
We can therefore select one of $ii,jj$ so that its occurrence at
$n_l+1$ ensures $\chi_l(T^{ml}x)=1$. The choice depends only on
$\mathcal F_{n_l}$.

The target heights $L_{ml}+\log(C_2B)$ increase in steps of at least
$m\log4>K$. The stopping times are thus nondecreasing, and a jump of
size at most $K$ can reach at most one target for the first time.
Consequently a good index shares its stopping time with no other
index. A jump at time $n$ accounts for at most
$(1+Z_n^*)\ind_{Z_n^*>K}$ bad indices. For fixed $0<c'<c/2$,
\eqref{eq:expmoment} gives
$$
 \E\left(\exp(c'(1+Z_n^*)\ind_{Z_n^*>K})\mid\mathcal F_{n-1}\right)
 \le1+C'e^{-cK/2}.
$$
Assume $J\ge R$. All relevant jumps occur by $mJ+R\le(m+1)J$.
Since $m=\lceil K/\log4\rceil+1$, we can and do require
$(m+1)C'e^{-cK/2}<c'/4$ when choosing $K$, before fixing
$\tau,\epsilon$. Successive conditioning and the exponential Markov
inequality give
$$
 \PP(\#\{l:l\text{ is bad}\}>J/2)
 \le e^{-c'J/2}(1+C'e^{-cK/2})^{(m+1)J}
 \le e^{-c'J/4}.
$$

Let $G_l$ be the event that $l$ is good, and $E_l$ the event that
$l$ is good and the selected pair occurs. The conditional lower
bound gives $\PP(E_l\mid\mathcal F_{n_l})\ge p_0\ind_{G_l}$. We deduce
$$
 \E\prod_{l=1}^J
 \frac{1-\tau\ind_{E_l}}{1-\tau p_0\ind_{G_l}}\le1 .
$$
In fact the conditional expectation of the $l$th factor given
$\mathcal F_{n_l}$ is at most one. All earlier factors are measurable
at that time. A strictly earlier stop has already revealed its next
pair, and coincident stops correspond to bad indices, whose factors
are one. Conditioning from $J$ down to $1$ proves the inequality.

On paths with at least $J/2$ good indices, the product of the
denominators is at most $(1-\tau p_0)^{J/2}$. On the other paths
bound each cutoff factor by one. Since
$\chi_l(T^{ml}x)\ge\ind_{E_l}$, the expectation in \eqref{eq:iterate}
is at most
$$
 e^{-c'J/4}+(1-\tau p_0)^{J/2}.
$$
Both terms decay exponentially in $J$. Choosing $\epsilon$ small
enough to absorb the factor $(1+C_m\epsilon)^{2J}$ gives
$\int F_J^2\,d\nu\ll\rho_1^J$ for some $\rho_1<1$ whenever $J\ge R$.

\subsection{Control on the full interval}
For $n\ge R$ write $n=Jm+s$ with $R\le s<R+m$. Every cylinder of
$s$ pairs has length at most $4^{-s}\le1/B$. By the logarithmic
derivative bound for $F_J$ and \eqref{eq:gibbs},
$$
 \sup_{x\in I}P^s(F_J^2)(x)\ll e^{2D}\int F_J^2\,d\nu.
$$
Indeed, on each such cylinder the maximum of $F_J^2$ is at most
$e^{2D}$ times its conditional mean, and the corresponding weight is
bounded by a constant times the cylinder mass. Apply Cauchy--Schwarz
to the final $s$ pairs, using $\sum p_v D_v^{2u}\le e^{C\epsilon s}$.
For the derivative, \eqref{eq:P} and \eqref{eq:cone} cost at most
another factor $O(B)$, canceled by the normalization in $\|\cdot\|_B$.
Thus for $J\ge R$ and $\|f\|_B\le1$,
$$
 \|P_{u+it,\pi}^n f\|_B\ll e^{C\epsilon s}\rho_1^{J/2}.
$$
Since $s\ll_m1+\log B$, replacing $J$ by $(n-s)/m$ costs at most
a power of $B$. In all remaining cases $n=O_m(1+\log B)$, so the
uniform one-step bound from \eqref{eq:P} and \eqref{eq:mom} suffices
after increasing that power. This proves Proposition~\ref{prop:freq}.

Sum the powers for $|t|\ge t_0$ and use the disk from
\eqref{eq:schur} for $|t|<t_0$, narrowing the strip as necessary.
Passing between $\|\cdot\|_B$ and the $C^1$ norm costs at most $B$.
For fixed $s$ with $\Re s>\delta$ the powers already decay
geometrically on $C^1$ by \eqref{eq:P} and $D_v\le4^{-n}$. This
proves (ii) under (i), including the stated polynomial bound.

\section{Sharp balls and a length weight}\label{sec:hard}
\subsection{Moving the real pole}

We weight a word $v$ by the additional factor $e^{-u n(v)}$ for
$0\le u\le u_0$. Here $u$ is a real parameter independent of $s$.
The new real root $\delta(u)$ satisfies $\lambda(\delta(u))=e^u$.
In particular $\delta(0)=\delta$ and the bound
$\lambda(\delta)\le4^{\delta(u)-\delta}\lambda(\delta(u))$ gives
$0\le\delta-\delta(u)\le u/\log4$. The resolvent
\begin{equation}\label{eq:K}
 K_{s,\pi,u}=(1-e^{-u}\LL_{s,\pi})^{-1}
\end{equation}
retains the uniform bounds off a disk about $\delta$ for small $u_0$.
Indeed, Proposition~\ref{prop:freq} holds with the additional
factor $e^{-un}$, and at bounded frequencies away from the pole we
may perturb the inverse directly. On the disk the scalar Schur
complement takes the form
$$
 u+a_*(s-\delta)+O((|u|+|s-\delta|)^2).
$$
On a sufficiently small fixed circle about $\delta$ the term
$a_*(s-\delta)$ dominates the others once $u_0$ is small enough.
Rouch\'e's theorem gives one simple zero inside, and the positive
eigenfunction at $\delta(u)$ identifies this zero. Fix a smaller
strip first, then decrease $u_0$ so that the zero remains in the
middle half of the strip. The inverse on the orthogonal complement
of the invariants remains holomorphic throughout.

Write $s_0=\delta(u)$ and choose a probability $\mu$ satisfying
$e^{-u}\LL_{s_0}^*\mu=\mu$. To obtain it, normalize the positive
operator $e^{-u}\LL_{s_0}$ by a right eigenfunction as in
Section~\ref{sec:real}, divide the resulting stationary measure by
that eigenfunction and normalize its mass. The right eigenfunction normalized
at zero is given by
\begin{equation}\label{eq:kernel}
 H_{s_0}(x)=\int_I(1+xy)^{-2s_0}\,d\mu(y).
\end{equation}
Indeed the formula for $h_v$ gives
$$
 D_v(x)^s(1+y h_v(x))^{-2s}
       =(d+cx+by+axy)^{-2s}.
$$
The transpose of $g_v$ is the matrix of the reversed word, with the
same weight. Hence the right side is unchanged if we reverse the word
and interchange $x,y$. Summing over pairs and integrating against
$\mu$ in $y$ transfers $e^{-u}\LL_{s_0}$ from the first variable to
the second. The left eigenmeasure relation proves
\eqref{eq:kernel}.

Let $m_{s_0}=\mu(H_{s_0})$ and
$a_{s_0}=-e^{-u}\lambda'(s_0)=-1/\delta'(u)$, where the last
identity follows by differentiating $\lambda(\delta(u))=e^u$.
Both $m_{s_0}$ and $a_{s_0}$ are bounded above and away from zero,
by \eqref{eq:kernel}, \eqref{eq:schur} and uniform analytic
perturbation of the simple eigenvalue. More explicitly, differentiation
of the eigenfunction equation and application of $\mu$ give
$\lambda'(s_0)=\mu(\LL'_{s_0}H_{s_0})/m_{s_0}$.
The scalar residue in \eqref{eq:K} is consequently
$H_{s_0}\otimes\mu/(a_{s_0}m_{s_0})$.
Since $T_{s_0}$ commutes with its square, it preserves the simple
eigenline, and the same holds for the dual. Positivity determines
the one-digit eigenvalue as $e^{u/2}$ in both cases.

\subsection{A series over suffixes}
The two cutoffs depend on both ends of a word, while the transfer
operator acts at a single point. To separate the ends, define
$$
 W_F(x,y)=(1+x^2)(1+y^2),\quad W_T(x,y)=(1+xy)^2 .
$$
For $g=g_v$ with $v$ nonempty and even,
$a/d=x_v y_v+d^{-2}$ by the determinant identity. Consequently, for
either $R=R_F$ or $R_T$,
$$
 R(g)^2=d_v^2 W_R(x_v,y_v)(1+O(d_v^{-2})),
$$
where $W_R$ denotes the corresponding function. Let
$V_s(x,y)=W_R(x,y)^{-s}$. For a nonempty suffix $v$ of whole pairs
write $v^-$ for the suffix obtained by deleting its first pair.
Use the conventions $x_\emptyset=y_\emptyset=0$, $g_\emptyset=I_2$,
$n(\emptyset)=0$ and $w(\emptyset)=d_\emptyset=1$. We telescope the
second variable using
$$
 \Delta_{v,s}=V_s(\cdot,y_v)-V_s(\cdot,y_{v^-}),\quad
 \Delta_{\emptyset,s}=V_s(\cdot,0).
$$
After reversal, $v$ and $v^-$ have a common prefix of $n(v)-1$
pairs. Thus $|y_v-y_{v^-}|\le4^{1-n(v)}$. The first derivative in
$y$ and the mixed derivative of $V_s$ give, on our strip,
\begin{equation}\label{eq:tel}
 \|\Delta_{v,s}\|_{C^1}\ll (1+|\Im s|)^2 4^{-n(v)} .
\end{equation}

For a bounded operator $K$ on $C^1(I,V)$ define
$\Phi_{s,\pi,u}(K)$ on $V$ by
\begin{equation}\label{eq:Phi}
 \Phi_{s,\pi,u}(K)e=
 \sum_v w(v)e^{-u n(v)}d_v^{-2s}
       \pi(g_v^{-1})\left[K(\Delta_{v,s}e)\right](x_v),
\end{equation}
where $v$ ranges over all suffixes of whole pairs, including the
empty word. For $|\Re s-\delta|\le\epsilon_0$, the sum of the
absolute scalar weights at length $2k$ is $O(\exp(C\epsilon_0 k))$
by \eqref{eq:mom} and the bounds for $H$. Choose
$0<\epsilon_0<\delta_\B-1/2$ so that the closed strip lies inside
the preceding one and $\exp(C\epsilon_0)<2$. Decrease $u_0$ if needed.
The factor $4^{-k}$ in \eqref{eq:tel} ensures locally uniform
convergence in operator norm. Thus $\Phi$ is analytic in $s$ as a
map on operators, with norm $O((1+|\Im s|)^2)$.

For $\Re s>\delta$ we have
\begin{equation}\label{eq:dir}
 \sum_{g=g_v\in\Gamma_\A} w(v)e^{-u n(v)} R(g)^{-2s}\pi(g^{-1})
   =\Phi_{s,\pi,u}(K_{s,\pi,u})-I_V+E(s).
\end{equation}
To prove the identity, first replace $R(g)^{-2s}$ by
$d_v^{-2s}V_s(x_v,y_v)$. Integrating in the real logarithm between
these heights gives an unweighted error
$O((1+|\Im s|)d_v^{-2\Re s-2})$ per word on the strip. By
\eqref{eq:concat}, its weighted sum $E(s)$ is holomorphic there and
bounded in operator norm by
$C(1+|\Im s|)\sum_{k\ge0}4^{-k}e^{C\epsilon_0 k}$.

Now telescope $V_s$ over all suffixes of a word, starting with
the empty suffix. If $v'$ is the prefix preceding $v$, then
$$
 x_{v'v}=h_{v'}x_v,\quad d_{v'v}=d_v(c_{v'}x_v+d_{v'}),\quad
 g_{v'v}^{-1}=g_v^{-1}g_{v'}^{-1},
$$
where $c_{v'}$ is the lower left entry of $g_{v'}$. In particular,
$d_{v'v}^{-2s}=d_v^{-2s}D_{v'}(x_v)^s$. Thus summation over prefixes
of $k$ pairs produces $(e^{-u}\LL_{s,\pi})^k$ on the input
$\Delta_{v,s}e$ at $x_v$. Absolute convergence for $\Re s>\delta$
permits summation over $k$, giving \eqref{eq:K}. The term $-I_V$
removes the empty word. This proves \eqref{eq:dir} and continues
the series to the strip, with uniform polynomial bounds away from
the scalar pole.

\subsection{Residues and removal of smoothing}
Only the invariant component contributes to the residue at $s=s_0$.
In the scalar case, apply \eqref{eq:Phi} to $H_{s_0}\otimes\mu$.
The partial sum over suffixes of at most $k$ pairs telescopes to
$$
 \sum_{n(v)=k} w(v)e^{-uk}d_v^{-2s_0}H_{s_0}(x_v)
         \int V_{s_0}(x,y_v)\,d\mu(x).
$$
Indeed, the eigenfunction equation sums the weights of all extensions
by one pair on the left to the parent weight. On the other hand,
\eqref{eq:kernel} gives
$$
 d_v^{-2s_0}H_{s_0}(x_v)=\int D_{v^{\rm rev}}(t)^{s_0}\,d\mu(t),
$$
where $\mathrm{rev}$ reverses the digits. Since
$y_v=h_{v^{\rm rev}}(0)$, replacing $y_v$ by $h_{v^{\rm rev}}(t)$ in
the integral of $V_{s_0}$ costs $O(4^{-k})$ after summation. Here
the parent weights sum to $H_{s_0}(0)=1$. Reversal preserves digit
weights, so applying the left eigenmeasure relation $k$ times gives
the limit $\iint V_{s_0}(x,y)\,d\mu(x)d\mu(y)$. For the trace this
integral is $m_{s_0}$ by \eqref{eq:kernel}. For the Frobenius norm
it factors into two identical integrals. Dividing by
$a_{s_0}m_{s_0}$ thus gives the residue $r_R(u)\Pi$, where
\begin{equation}\label{eq:res}
 r_T(u)=1/a_{s_0}=-\delta'(u),\quad
 r_F(u)=\frac{\mu((1+x^2)^{-s_0})^2}{a_{s_0}m_{s_0}} .
\end{equation}

For $0<h\le1/2$ choose smooth nonincreasing functions $\psi_+,\psi_-$ bounding
$\ind_{[0,1]}$ from above and below, equal to one up to $1-h$ and
zero beyond $1+h$, with derivatives of order $j$ bounded by $C_jh^{-j}$.
Their Mellin transforms $\int_0^\infty \psi_\pm(y)y^{s-1}\,dy$ equal
$1/s_0+O(h)$ at $s_0$, since the difference from the sharp cutoff
is supported in $[1-h,1+h]$. On the strip $J$ integrations by parts
give the bound $O_J(h^{-J}(1+|\Im s|)^{-J})$. Apply Mellin inversion
to $R(g)^2/X^2$ in \eqref{eq:dir}, starting on $\Re s=\delta+\epsilon_0$,
where the series converges absolutely. Take $J$ larger by at least
two than the polynomial growth exponent. Then the horizontal
integrals vanish as their heights tend to infinity, and moving to
$\Re s=\delta-\epsilon_0$ gives either smoothed count as
$$
 r_R(u)\Pi X^{2s_0}(1/s_0+O(h))
     +O_{\op}(h^{-J}X^{2\delta-2\epsilon_0}).
$$
Unitarity and nonnegative digit weights bound the operator norm of
the difference between the sharp and upper counts by the scalar sum
with the difference of the two smooth cutoffs. Applying the preceding
estimate to both scalar counts bounds this difference by
$O(hX^{2s_0}+h^{-J}X^{2\delta-2\epsilon_0})$.
Taking $h=X^{-\epsilon_0/J}$ for large $X$, and enlarging the
implied constant for bounded $X$, proves
\begin{equation}\label{eq:weighted}
 \sum_{R(g_v)\le X} w(v)e^{-u n(v)}\pi(g_v^{-1})
 =c_R(u)X^{2\delta(u)}\Pi +O_{\op}(X^{2\delta-\eta}),
 \quad c_R(u)=r_R(u)/\delta(u),
\end{equation}
for some uniform $\eta>0$. As throughout the counting argument, the
sum runs over nonempty even words. The same two functions also
bound the strict cutoff. The constants $c_R(u)$ are uniformly
bounded above and away from zero by \eqref{eq:res}. Decreasing $u_0$
once more ensures $2\delta(u)>2\delta-\eta/2$. At $u=0$ with
zero-one weights, \eqref{eq:weighted} gives (iii) for both heights.

\section{Obstructions to a uniform gap}\label{sec:necessary}
\subsection{The congruence obstruction}

Suppose a prime $p$ divides every digit difference of $\B$, and take
$\A=\B$. All digit pairs have the same image in $G_p$. They generate
a cyclic subgroup, which is proper since $G_p$ is nonabelian.
In the regular representation subtract the mean from the indicator
of this subgroup. The resulting vector is nonzero and orthogonal
to the constants, but every pair fixes it. On functions taking
values in its span the scalar pole therefore persists, contrary
to (ii). On this vector the sum in (iii) acts by the full scalar
count. The scalar case of (iii) gives a positive main term for that
count, whereas the projection in \eqref{eq:count} kills the vector.
This contradicts (iii) for either height.

\subsection{A block of distant digits}
Assume now that $\delta_0=\delta_\B\le1/2$, and give each digit of
the indicated alphabet weight one. For large integers $M$ set
$$
 \A_M=\B\cup\{M,\ldots,M+\lfloor M^{2\delta_0}\rfloor-1\},
 \quad \tau=2\log M,
$$
so the added block has bounded total weight at the base exponent.
We track the resulting poles as $M\to\infty$. Perturbations of
dimension for conformal systems are studied, for example, in
\cite{DFSU}. Here the perturbation depends on both $M$ and the
complex spectral parameter.

Let $T_s$ denote the one-digit scalar operator on $\B$ and $Y_s$
the contribution of the new block. By the fixed-alphabet argument
of Section~\ref{sec:real}, $T_{\delta_0}^2$ has a simple eigenvalue
one with right eigenfunction $H>0$ and left eigenmeasure $\mu$.
Normalize them by $\mu(H)=1$. Then $1-T_{\delta_0}^2$ is invertible
on $\ker\mu$. Define
$$
 a=-\mu\left(\left.\partial_s(T_s^2)\right|_{s=\delta_0} H\right)>0,
 \quad R_0 f=f(0)\ind,\quad b=2H(0)\mu(1)>0,
$$
where $\ind$ denotes the constant function one. Commutation and
positivity give $T_{\delta_0}H=H$ and $T_{\delta_0}^*\mu=\mu$.

For small complex $z$, in the operator norm on $C^1$, we have
\begin{equation}\label{eq:far}
 Y_{\delta_0+z}=e^{-\tau z}
      \left(c_* R_0+O(|z|+M^{-\sigma})\right),\quad
 c_*=\begin{cases}1&\delta_0<1/2,\\ \log2&\delta_0=1/2.\end{cases}
\end{equation}
Here $\sigma>0$ depends only on $\B$. Indeed, for each new digit $a$
the factor left after extracting $M^{-2z}$ from $(a+x)^{-2z}$ is
$1+O(|z|)$ uniformly, since $1\le(a+x)/M\le2$.
For $\delta_0<1/2$ the weights $(a+x)^{-2\delta_0}$ sum to
$1+O(M^{-2\delta_0}+M^{2\delta_0-1})$ by comparing each term with
$M^{-2\delta_0}$ and accounting for the integer part. At equality
the sum is $\log2+O(1/M)$ by integral comparison.
Replacing $f(h_a x)$ by $f(0)$ costs $O(\|f\|_{C^1}/M)$.
Differentiating the summands in $x$ gives the same bound after
summation and removal of the common exponential.

Use the splitting $\C H\oplus\ker\mu$ for
$1-(T_{\delta_0+z}+Y_{\delta_0+z})^2$. When $|z|+|e^{-\tau z}|$ is
small, the lower diagonal block remains invertible with bounded
inverse. The two off-diagonal blocks are $O(|z|+|e^{-\tau z}|)$.
Hence \eqref{eq:far} gives the scalar Schur complement
$$
 S_M(z)=az-bc_*e^{-\tau z}
 +O((|z|+|e^{-\tau z}|)^2+M^{-\sigma}|e^{-\tau z}|).
$$
The coefficient of $e^{-\tau z}$ follows from
$\mu((T_{\delta_0}R_0+R_0T_{\delta_0})H)=b$.

For the rest of this section $u$ denotes the positive solution of
$ue^u=\tau b c_*/a$, independently of the preceding length weight.
This choice balances the two leading terms of $S_M$.
With $z=(u+w)/\tau$ we have $e^{-\tau z}=au e^{-w}/(\tau bc_*)$,
so uniformly on each fixed compact set of $w$,
$$
 \frac{\tau}{au}S_M(z)=1+w/u-e^{-w}+O(u/\tau+M^{-\sigma}).
$$
Since $u\to\infty$ and $u/\tau=(bc_*/a)e^{-u}$, the error is
$o(u^{-k})$ for each fixed $k$. The limiting function $1-e^{-w}$
has simple zeros at $v=2\pi i j$, $j\in\Z$. Rouch\'e's theorem on
a small circle about each fixed $v$ yields a unique simple zero
$w_j=v+o(1)$ of the rescaled complement there.
Conjugation fixes $w_0$. Solving the lower block equation with
first component $H$ gives an eigenfunction $H+O_{C^1}(u/\tau)$
at this real zero. It is strictly positive for large $M$. Thus,
writing $s_j=\delta_0+(u+w_j)/\tau$, we have $s_0=\delta_{\A_M}$.

Using the logarithm near one gives
$w_j=v-\log(1+w_j/u)+o(u^{-3})$.
First $w_j=v+O_j(u^{-1})$, then $w_j=v-v/u+O_j(u^{-2})$.
Inserting this in the quadratic Taylor expansion of the logarithm yields
$$
 w_j=v-v/u+(v+v^2/2)/u^2+O_j(u^{-3}).
$$
The upper left entry of the inverse is $1/S_M(z)$, so these zeros
are genuine poles. Subtracting the expansion at $j=0$ gives
\begin{equation}\label{eq:poles}
 \delta_{\A_M}-\Re s_j=
 \frac{2\pi^2j^2+O_j(1/u)}{\tau u^2},\quad
 \Im s_j=\frac{2\pi j+O_j(1/u)}{\tau}.
\end{equation}
For $j=1$ the positive horizontal distance to the real root tends to
zero, ruling out (ii) already for the trivial representation.

\subsection{Detecting the poles in both counts}
To disprove (iii) with a uniform implied constant it suffices to
compare two radii. Write $\Delta_M=\delta_{\A_M}-\delta_0$.
A word containing a new digit has $d_v\ge M$, and both heights
are at least $d_v$. Thus the counts for $\A_M$ and $\B$ agree at
$X=M^{1/4}$ and $Y=M^{1/2}$. Applying (iii) to the two alphabets
at each radius and dividing by the corresponding power for $\A_M$
would give
$$
 c_{\A_M,R}=c_{\B,R} X^{-2\Delta_M}+O(X^{-\eta})
          =c_{\B,R} Y^{-2\Delta_M}+O(Y^{-\eta}).
$$
But $\Delta_M\to0$ and $\Delta_M\log M\to\infty$. The ratio of the
second main term to the first is $M^{-\Delta_M/2}\to0$, whereas
$X^{-\eta}=o(X^{-2\Delta_M})$. This contradiction completes the proof
of Theorem~\ref{thm:criterion}.

In fact the exponent cannot be uniform even if the implied constant
depends on the alphabet. We show that the pole $s_1$ survives in both
scalar counting series. Fix a bounded connected
rectangle in the $w$-plane containing $0,1,2\pi i$ in its interior.
Apply \eqref{eq:dir} to $\A_M$ with the trivial representation and
length weight one. Even though $\delta_0\le1/2$,
the series defining $\Phi$ and $E$ still converge locally uniformly
in this rectangle for all large $M$. Indeed, with $\sigma'=\Re s$,
positivity and \eqref{eq:far} give
$$
 (T_{\sigma'}+Y_{\sigma'})^2 H\le(1+C u/\tau) H,\quad
 \sum_{n(v)=k}d_v^{-2\sigma'}\ll(1+C u/\tau)^k .
$$
For the second bound iterate the first and use that $H$ is bounded
away from zero. Since $1+Cu/\tau<2$ for large $M$, the geometric
decay in \eqref{eq:tel} and in the error for the two heights ensures
convergence. The identity holds by absolute convergence to the right
of the real root in the rectangle, a nonempty region since $w_0=o(1)$.
It therefore holds throughout by meromorphic continuation.

Block inversion writes the singular term as $S_M(z)^{-1}K_M(s)$,
where $K_M(s)=H\otimes\mu+O(u/\tau)$ is analytic in the rectangle.
At each fixed suffix length $2k$ the total absolute weight of terms
containing a new digit is $O_k(u/\tau)$ by \eqref{eq:far} applied at
$\sigma'$. The remaining terms involve only the fixed base, and
$s_1\to\delta_0$. Dominated convergence in \eqref{eq:Phi} gives
$$
 \Phi_{s_1,1,0}(K_M(s_1))
   \longrightarrow \Phi_{\delta_0,1,0}^{\B}(H\otimes\mu)>0,
$$
where the superscript denotes the base alphabet. To see strict
positivity, telescope as in the residue calculation. The parent
weights sum to $H(0)>0$, and $V_{\delta_0}$ is bounded below by a
positive constant. Thus the coefficient of $1/S_M(z)$ does not
vanish at $s_1$ for either height.

A scalar counting error $O_{\A_M}(X^{2\delta_{\A_M}-\eta_M})$ would
give, by partial summation, a holomorphic remainder in
$\Re s>\delta_{\A_M}-\eta_M/2$. Indeed, its integral against
$2sX^{-2s-1}\,dX$ converges locally uniformly there, and the main
term gives only the real pole. Consequently \eqref{eq:poles} implies
$$
 \eta_M\le \frac{4\pi^2+O(1/u)}{\tau u^2}.
$$
This upper bound uses only the pole at $s_1$, regardless of whether
another pole lies closer to the critical line.

\section{Squarefree discriminants}\label{sec:sieve}
\subsection{Local conditions}

When the dimension is sufficiently close to one, we obtain asymptotic
formulas for the matrix counts for which Bourgain and Kontorovich
proved lower bounds in \cite[Theorem~1.23]{BK2} and
\cite[Theorem~1.12 in the preprint]{BK3}. We can also require both
discriminants to be squarefree and relatively prime by sieving their
product. Throughout this section $\delta$ is the weighted root at $u=0$.
Fix
$$
 \DD\in\{1,D_1,D_2,D_1D_2\}.
$$
For $\omega\in G_q$, let $\beta_{q,\omega}(d)$ be the proportion of
elements $g$ of $G_{[q,d^2]}$ satisfying both $g\equiv\omega\bmod q$
and $d^2\mid\DD(g)$. Here $[q,d^2]$ denotes the least common multiple.
With $\mu_{\rm Mob}$ denoting the M\"obius function, define
$$
 \Sa_{\DD}(q,\omega)=\sum_{d\ge1}\mu_{\rm Mob}(d)\beta_{q,\omega}(d)
$$
We omit the arguments when $q=1$. A class $\omega$ is \emph{admissible}
if, for each $p^a\parallel q$, its reduction modulo $p^a$ has a lift
modulo $p^{\max(a,2)}$ for which $p^2\nmid\DD$.

\begin{theorem}\label{thm:sieve}
Assume (i) of Theorem~\ref{thm:criterion} and take the digit weights
of Section~\ref{sec:real}, with $w_a=1$ on $\B$. There exist
$\xi,\theta,\sigma>0$ depending only on $\B$ such that, whenever
$\delta>1-\xi$ and $q\le X^\theta$, we have for every admissible
$\omega\in G_q$ and either cutoff
\begin{equation}\label{eq:sieve}
 \sum_{\substack{R(g_v)\le X,\ g_v\equiv\omega\bmod q\\
                  \DD(g_v)\ \mathrm{squarefree}}} w(v)
 =\Sa_{\DD}(q,\omega)c_R(0) X^{2\delta}
       (1+O(X^{-\sigma})).
\end{equation}
Moreover, $\Sa_{\DD}(q,\omega)\gg q^{-6}$ for every admissible class.
There are no solutions in a nonadmissible class.
\end{theorem}

We first compute the local proportions. For an odd prime $p$, the
proportion of matrices in $G_{p^2}$ with $p^2\mid D_1$ is
$$
 \beta_1(p)=\frac{2(p^2+p-1)}{p^2(p^2-1)} .
$$
Indeed, the trace must be $2$ or $-2$ modulo $p^2$. For a fixed sign
$\varepsilon=\pm1$, the condition $a+d=2\varepsilon$ modulo $p$ gives
$bc=-(a-\varepsilon)^2$. There are $2p-1$ choices of $(b,c)$
when $a=\varepsilon$ and $p-1$ for each other $a$, giving $p^2$
matrices in all. Every lift of $\varepsilon I_2$ in $G_{p^2}$ has
trace $2\varepsilon$ modulo $p^2$, since the determinant condition
forces the first-order correction to have trace zero. This gives
$p^3$ lifts. At each of the other $p^2-1$ matrices the differential
of the trace on the group is nonzero, so exactly $p^2$ of the lifts
have the prescribed trace. Summing over both signs and dividing by
$|G_{p^2}|=p^4(p^2-1)$ gives the formula.

To treat $D_2$, write $s=a+d$, $v=b-c$, $j=a-d$, $k=b+c$ and
$t=a^2+b^2+c^2+d^2$. The determinant condition gives
\begin{equation}\label{eq:norm}
 s^2+v^2=t+2,\quad j^2+k^2=t-2 .
\end{equation}
Conversely, the change of coordinates is invertible at odd primes,
and subtracting the two equations recovers the determinant condition,
as in \cite{BK3}. Write $\chi=(-1/p)$ for the Legendre symbol.
Modulo $p$, the split or nonsplit norm map gives $p-\chi$
representations of each nonzero value as a sum of two squares and
$p+(p-1)\chi$ representations of zero. Each nonzero pair has $p$
lifts to a given value modulo $p^2$ above its value modulo $p$.
All $p^2$ lifts of the origin represent zero modulo $p^2$. Thus the
counts modulo $p^2$ are $p(p-\chi)$ at a unit and
$p^2+p(p-1)(1+\chi)$ at zero. For each of the two choices
$t\equiv\pm2\bmod p^2$, one right-hand side in \eqref{eq:norm} is
a unit and the other vanishes. The proportion with $p^2\mid D_2$ is
therefore
$$
 \beta_2(p)=\frac{2p(p-\chi)(p^2+p(p-1)(1+\chi))}{p^4(p^2-1)} .
$$

A square dividing the product can also arise from $p\mid D_1$ and
$p\mid D_2$. These conditions force $s=\pm2$ and $v^2=0$ or $-4$
modulo $p$. For each such pair $(s,v)$, \eqref{eq:norm} leaves
$O(p)$ choices of $(j,k)$. Thus this third proportion, like the first
two, is $O(p^{-2})$. The matrix with rows $(1,1),(2,3)$ has
$D_1=12$ and $D_2=221$, so the product avoids every odd prime square.
At $p=2$ we need $s$ odd for $D_1$ and $t$ odd for $D_2$.
Of the six matrices modulo two, four have $t$ odd and two have $s$
odd, both of the latter among the four. Consequently
\begin{equation}\label{eq:products}
 \Sa_{D_1}=\frac13\prod_{p>2}(1-\beta_1(p)),\quad
 \Sa_{D_2}=\frac23\prod_{p>2}(1-\beta_2(p)),\quad
 \Sa_{D_1D_2}>0 .
\end{equation}

For squarefree $d$, dropping the congruence modulo $q$ and multiplying
the local bounds gives $\beta_{q,\omega}(d)\le C^{\omega_0(d)}d^{-2}$,
where $\omega_0(d)$ counts the distinct prime factors of $d$. The
series for $\Sa_{\DD}(q,\omega)$ therefore converges absolutely.
By the Chinese remainder theorem it equals $|G_q|^{-1}$ times the
product of the local proportions avoiding $p^2\mid\DD$, conditional
on the prescribed congruence. For an admissible class and $p\parallel q$,
at least one of the $p^3$ lifts works. For $p^2\mid q$ the local factor
is one. The product over $p\nmid q$ is bounded below by the unrestricted
product. Since $|G_q|\le q^3$ and $\prod_{p\parallel q}p^{-3}\ge q^{-3}$,
we obtain the stated lower bound.

\subsection{The large square divisors}
Choose $0<\lambda<\min(\eta/16,1/4)$ and set $Y=X^\lambda$.
In the M\"obius inversion for squarefreeness, consider first squarefree
$d\le Y$. Apply \eqref{eq:weighted} at $u=0$ to the point mass at the
identity in the regular representation modulo $[q,d^2]$. Test against
the indicator of the inverses of the classes defining $\beta_{q,\omega}(d)$.
Its Euclidean norm is at most $(qd^2)^{3/2}$. Summing over $d\le Y$
gives a total error of $O(q^{3/2}Y^4 X^{2\delta-\eta})$. The bound on
$\beta_{q,\omega}(d)$ allows us to extend the main term to all $d$
at a cost of $O_\epsilon(X^{2\delta}Y^{-1+\epsilon})$.

For the tail we may discard the weights and congruence condition and
count all pairs of a matrix and a squarefree $d>Y$ with $d^2\mid D_1D_2$.
The entries of a nonempty even word are positive and bounded by the
bottom right entry. Hence $2<s\ll X$ and $2<t\ll X^2$ for either
cutoff. Assign each odd prime $p\mid d$ to one of the conditions
it satisfies among
$$
 p^2\mid D_1,\quad p^2\mid D_2,\quad p\mid D_1\ \text{and}\ p\mid D_2 .
$$
The product of the odd primes exceeds $Y/2$, so in at least one of
the three groups their product $e$ exceeds $Z=(Y/2)^{1/3}$.

If the first group has product $e>Z$, each of its prime squares divides
exactly one of $s-2$ and $s+2$. Splitting $e$ accordingly gives an
$l>\sqrt Z$ such that $l^2\mid s-2$
or $l^2\mid s+2$. Summing $O(1+X/l^2)$ over $\sqrt Z<l\ll\sqrt X$
gives $O(X/\sqrt Z+\sqrt X)$ possible traces. For each trace we have
$O(X)$ choices of $a$, and the divisor bound applied to
$bc=a(s-a)-1>0$ gives $O_\epsilon(X^{1+\epsilon})$ matrices in all
for that trace. In the second group, splitting the factors of
$(t-2)(t+2)$ gives $O(X^2/\sqrt Z+X)$ possible values of $t$.
For each value both right-hand sides of \eqref{eq:norm} are positive,
so the two-squares bound gives $O_\epsilon(X^\epsilon)$ matrices.

For the third group fix $s$ and an odd squarefree divisor $e>Z$ of
$s^2-4$. The condition $v^2=0$ or $-4$ at each prime dividing $e$
allows at most $3^{\omega_0(e)}$ residues modulo $e$. Since $|v|\ll X$,
the number of possible $v$, summed over these divisors, is
$O_\epsilon(X^\epsilon(1+X/Z))$ by the divisor bound.
The first equation in \eqref{eq:norm} determines $t$ from $s,v$,
and the second leaves $O_\epsilon(X^\epsilon)$ choices of $(j,k)$.

For each matrix the number of possible $d$ is bounded by the number
of divisors of $D_1D_2\ll X^6$. Taking the auxiliary exponents in the
divisor bounds sufficiently small and using $Z^{-1/2}\ll Y^{-1/6}$,
we obtain a total tail of $O_\epsilon(X^{2+\epsilon}Y^{-1/6})$.
Choose $2\xi<\lambda/24$, $\epsilon<\lambda/24$ and $\theta<\lambda/200$.
After division by the main term, which is $\gg q^{-6}X^{2\delta}$,
the three errors are bounded by constant multiples of
$X^{15\theta/2+4\lambda-\eta}$, $X^{6\theta-\lambda(1-\epsilon)}$
and $X^{6\theta+2\xi+\epsilon-\lambda/6}$, respectively.
All three exponents are negative. This proves Theorem~\ref{thm:sieve}.
The dimension hypothesis holds for every sufficiently large initial
alphabet. A sparse alphabet can have arbitrarily large maximum digit
without satisfying this hypothesis.

\section{Primitive and reciprocal classes}\label{sec:classes}
\subsection{The trace count for cycles}

Call an even word \emph{primitive} if it is not a power of a shorter
even word. We identify words that differ by a cyclic shift through an
even number of digits, and write $\mathcal P_\A(X)$ for the resulting
primitive classes of trace at most $X$. Both the trace and the product
weight $w(v)$ are constant on each class.

These rotations give the oriented hyperbolic conjugacy classes with
the prescribed digits. To see this, recall the free product presentation
$\PSL(\Z)=\langle S,D:S^2=D^3=1\rangle$, where
$S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$
and $D=SU$. Modulo the center we have $SD=U$ and $SD^2=L$.
A cyclically reduced word of length at least two in the free product
can thus be read, up to rotation, as a positive word in $L,U$.
Words using just one of the two letters are parabolic. For a
hyperbolic class, start at a transition from $U$ to $L$ and group
consecutive equal letters to obtain
$$
 L^{a_1}U^{a_2}\cdots L^{a_{2n-1}}U^{a_{2n}}=g_{a_1}\cdots g_{a_{2n}}.
$$
Cyclically reduced conjugates differ by a cyclic shift. Choosing
another transition from $U$ to $L$ rotates the digits by a whole
number of pairs, and every such rotation arises this way. Since a
period must preserve these transitions, primitivity agrees with the
definition above. In $\SL(\Z)$ we take the lift of positive trace.

\begin{theorem}\label{thm:cycles}
Assume (i) of Theorem~\ref{thm:criterion}. There exists $\eta_1>0$
such that for every conjugacy-invariant subset $C\subset G_q$ we have
\begin{equation}\label{eq:cycles}
 \sum_{\substack{[v]\in\mathcal P_\A(X)\\g_v\bmod q\in C}} w(v)
  =\frac{|C|}{|G_q|}\Li(X^{2\delta})
    +O\left(\sqrt{|C|}\,X^{2\delta-\eta_1}\right).
\end{equation}
If $\delta$ is uniformly close enough to one, the sum of the weights
over all classes with $D_1$ squarefree is
$\Sa_{D_1}\Li(X^{2\delta})+O(X^{2\delta-\eta_2})$ for some $\eta_2>0$.
Here $\Li(Y)=\int_2^Y dt/\log t$ for $Y>1$.
\end{theorem}

\begin{proof}
A primitive word has $n(v)$ distinct rotations by pairs. To give
each rotation the factor $1/n(v)$, integrate \eqref{eq:weighted}
for the trace cutoff over $0\le u\le u_0$. The missing part of the
integral of $e^{-u n(v)}$ is $e^{-u_0 n(v)}/n(v)$. By unitarity the
cost of restoring it is at most the scalar count at $u_0$, which
saves a fixed power of $X$ since $-\delta'(u)$ is bounded below by a
positive constant. The main term on the invariant subspace is
$$
 \int_0^{u_0}\frac{-\delta'(u)}{\delta(u)} X^{2\delta(u)}du
       =\Li(X^{2\delta})-\Li(X^{2\delta(u_0)}).
$$
The same bound on $-\delta'(u)$ gives a power saving for the second
term. In the regular representation apply the resulting estimate to
the point mass at the identity and test against the indicator of
$C^{-1}$. This gives the factor $|C|/|G_q|$ in the main term and
$\sqrt{|C|}$ in the error.

Suppose $v=(v')^j$ with $v'$ even and $j\ge2$. The larger eigenvalue
of $g_{v'}$ lies between $(3+\sqrt5)/2$ and $X^{1/j}$, since
$\tr g_{v'}\ge3$ and $\tr(g_{v'}^j)\le X$. Hence $j\ll\log X$ and
$\tr g_{v'}\le X^{1/j}+1$. As $w(v)\le w(v')$, the scalar trace
estimate at radius $X^{1/j}+1$ bounds the total weight of all such
powers by $O(X^\delta\log X)$ after summation over $j$. For the
remaining words the $n(v)$ rotations are conjugate by matrices in
$\SL(\Z)$, so their reductions all lie in $C$ or all lie outside it.
The factor $1/n(v)$ therefore counts each primitive class once.
This proves \eqref{eq:cycles}, decreasing $\eta_1$ if necessary.

For the squarefree count, use the small divisors in the proof of
Theorem~\ref{thm:sieve} with $\lambda<\eta_1/16$. The condition
$d^2\mid D_1$ defines a conjugacy-invariant subset modulo $d^2$,
so the preceding estimate applies to each term of the truncated
sum. For large divisors, the unweighted matrix count still bounds
the sum over classes, since each class has at least one representative
and all weights are at most one.
\end{proof}

\subsection{Reversal and palindromes}
A primitive class is \emph{reciprocal} if it is conjugate to its
inverse. Sarnak \cite{Sar} obtained the asymptotic $3X/8$ for
unrestricted digits. Bourgain and Kontorovich \cite{BK3} gave lower
bounds for the number of low-lying fundamental reciprocal geodesics.
We compute the leading constant for bounded digits, both with and
without the squarefree condition on the trace discriminant.
Squarefreeness implies fundamentality \cite[Lemma~1.14]{BK2},
which is the only direction we use.

\begin{theorem}\label{thm:recip}
Let $\B$ satisfy (i) and let $\A\supseteq\B$ be finite. With all
digit weights equal to one, the number of reciprocal classes in
$\mathcal P_\A(X)$ is
$$
 2c_{\A,F}X^{\delta_\A}+O(X^{\delta_\A-\eta_3}).
$$
If $\delta_\A$ is sufficiently close to one, the restriction to
squarefree $D_1$ multiplies the main term by $\Sa_{D_2}$ and retains
a uniform power saving. For the product weights of Section~\ref{sec:real},
both formulas hold for the weighted count with the root and Frobenius
constant corresponding to the squared digit weights $w_a^2$. The
condition on the root in the squarefree case then refers to these
squared weights as well.
\end{theorem}

\begin{proof}
In this proof let $T$ rotate a word by one digit and let $R$ reverse
the word. Conjugation by $S$ sends $U^{-1}$ to $L$ and $L^{-1}$ to
$U$. Hence inversion of a class corresponds to reversal of its digits.
If $v$ has $2n$ digits and represents a primitive reciprocal class,
there is a unique $h\bmod n$ with $Rv=T^{2h}v$. From
$RT^j=T^{-j}R$ we see that $T^jv$ is a palindrome exactly when
$T^{2(h-j)}v=v$, or equivalently $j\equiv h\bmod n$.

There are two such indices in $0\le j<2n$. Write $p(C)$ for the
number of palindromic representatives of a class $C$ under rotations
by pairs. The even indices enumerate $C$ once and the odd indices
enumerate $TC$ once. Thus $p(C)+p(TC)=2$, including when $TC=C$.
Rotation by one digit permutes the primitive reciprocal classes and
preserves the trace and the product weight. Summing the identity
with these weights shows that the weighted class count equals the
weighted count of primitive palindromic words. The argument also
preserves squarefreeness of $D_1$ and uses no further congruence
restriction.

Temporarily allow proper powers. Each palindrome of even length has
the form $v v^{\rm rev}$, where the half-word $v$ may have either
parity. Since $g_{v^{\rm rev}}=g_v^t$, the trace of the palindrome
is $\|g_v\|_F^2$ and its trace discriminant is $D_2(g_v)$. An even
half-word is therefore counted by \eqref{eq:weighted} at $u=0$ and
radius $\sqrt X$, or by Theorem~\ref{thm:sieve} at the same radius
if we require $D_2(g_v)$ to be squarefree.

For an odd half-word, multiply its matrix on the left by
$J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
This gives determinant one and preserves the Frobenius norm.
Write the half-word as an initial digit followed by an even word.
In the suffix formula \eqref{eq:Phi} replace each input $\Delta_{v,s}e$
by
$$
 x\longmapsto\sum_a w_a D_a(x)^s \Delta_{v,s}(h_a x)
                              \pi((Jg_a)^{-1})e .
$$
Indeed, for a decomposition $a v'v$ with $v'$ and $v$ even, the
inverse of $Jg_a g_{v'}g_v$ has factors $g_v^{-1}$, $g_{v'}^{-1}$
and $(Jg_a)^{-1}$ in this order. Thus the resolvent sums over $v'$,
and the initial digit always stays in the prefix as the suffix grows
by pairs from the right.

To justify this substitution, let $v$ now be the maximal even suffix
of $av$. Transposition gives
$y_{av}=h_{v^{\rm rev}}(h_a(0))$ and $y_v=h_{v^{\rm rev}}(0)$,
so $|y_{av}-y_v|\le4^{-n(v)}$. This replacement contributes a
holomorphic error as in \eqref{eq:dir}. Indeed, we can take the
strip narrow enough that $\Re s>1/2$ uniformly, since $\delta_\B>1/2$.
The sum over $a$ is then bounded by $\sum_a a^{-2\Re s}$, and
differentiation of the new input in $x$ costs at most an additional
factor $O(1+|\Im s|)$ in the $C^1$ estimate. For the original odd
matrix the determinant sign changes only the $O(d^{-2})$ relative
error in the squared height. The empty suffix now contributes
one-digit words, so there is no empty-word subtraction.

On the invariant subspace the extra digit acts by $T_\delta$ at
the pole. Since $\mu T_\delta=\mu$, the residue is unchanged.
The odd half-words thus contribute the same main term as the even
ones, with a uniform power saving. The large square divisors in the
$D_2$ sieve can be counted using \eqref{eq:norm} for $Jg_v$, since
$t>2$ even for a one-digit half-word. This proves the factor two
before the exclusion of powers.

If a palindrome is the $j$th power of its shortest even block with
$j\ge2$, comparison of the first and last blocks under reversal
shows that this block is itself a palindrome. Its trace is at most
$X^{1/j}+1$. The half-word count just obtained thus bounds the
loss from all powers by $O(X^{\delta_\A/2}\log X)$. For general
product weights, the weight of $v v^{\rm rev}$ is $w(v)^2$, so we
use $w_a^2$ on the half-word throughout, including in the root and
the leading constant. In the last estimate the weight of a repeated
block is bounded by that of the block itself, since $w(v)^j\le w(v)$.
\end{proof}

\section{Large digits under arithmetic conditions}\label{sec:digits}
\subsection{A conditional limit law}

Hensley \cite{Hen91} studied the largest digit of a rational ordered
by denominator and used inclusion--exclusion to count exceedances.
See also \cite{Hen92} for the dimension of bounded-digit sets and
\cite{Hein} for Poisson approximation in real expansions of fixed
length. Here the cutoff on the matrix allows the word length to vary.
We also impose the arithmetic conditions of Theorem~\ref{thm:sieve}.

Fix $R=R_F$ or $R_T$. Choose uniformly among the nonempty even words
in positive integers with $R(g_v)\le X$, conditional on
$g_v\equiv\omega\bmod q$ and on $\DD(g_v)$ being squarefree.
For $q=1$ and $\DD=1$ this is the unrestricted sample.
Let $L=\log X$ and fix finitely many pairwise disjoint nonempty
intervals $J_i=(b_i,c_i]$, $1\le i\le h$, with $b_i>0$. We allow
$c_i=\infty$, with $c_i^{-1}=0$ in this case. Let $N_i$ count
the positions at which the digit $a$ satisfies $a/L\in J_i$. Define
$$
 \lambda_i=\frac{12}{\pi^2}(b_i^{-1}-c_i^{-1}),\quad
 \Lambda=\sum_i\lambda_i,\quad
 p(\mathbf n)=e^{-\Lambda}\prod_i\frac{\lambda_i^{n_i}}{n_i!}.
$$

\begin{theorem}\label{thm:poisson}
There is an absolute $\theta>0$ such that the joint probabilities
$P_X(\mathbf n)=\PP(N_i=n_i,\ 1\le i\le h)$ satisfy, uniformly
for $q\le X^\theta$ and admissible classes, with $s=\sum_i n_i$,
\begin{equation}\label{eq:prob}
 P_X(\mathbf n)=p(\mathbf n)\left(1+
     (\Lambda-(s-\Lambda)^2)\frac{\log L}{L}\right)
                     +O_J(2^{-s}/L).
\end{equation}
Consequently the total variation distance from the law of independent
Poisson variables of means $\lambda_i$ is
$$
 \frac12 \E|\Lambda-(Z-\Lambda)^2|\frac{\log L}{L}+O_J(1/L),
 \quad Z\ \text{Poisson of mean }\Lambda .
$$
In particular, for each $c>0$ the probability that the largest digit
is at most $c\log X$ tends to $\exp(-12/(\pi^2 c))$.
\end{theorem}

\subsection{Scalar perturbation at the full Gauss map}
Take $\B=\{1,2\}$. For $0\le z_i\le1$ assign weight $z_i$ to digit
$a$ if $a/L\in J_i$ and weight one if $a/L$ belongs to none of the
intervals. Set all weights with $a>X$ to zero. This truncation leaves
the sample unchanged, since each digit is at most the bottom right
entry of its matrix, which in turn is at most $R(g_v)$.
Write $\delta_{\mathbf z}$ and $c_R(\mathbf z)$ for the weighted
root and the constant in \eqref{eq:weighted} at $u=0$.
The digits up to $L\min_i b_i$ have weight one for large $X$.
Comparison with this initial alphabet gives
$\delta_{\mathbf z}=1+O_J(1/L)$, so Theorem~\ref{thm:sieve} applies
uniformly to the marked and unmarked counts. Taking their ratio
cancels the local factor and gives the probability generating
function $G_X(\mathbf z)=\E\prod_i z_i^{N_i}$ in the form
\begin{equation}\label{eq:pgf}
 G_X(\mathbf z)=F_X(\mathbf z)+O_J(X^{-\sigma}),\quad
 F_X(\mathbf z)=
 \frac{c_R(\mathbf z)}{c_R(\mathbf 1)}
 X^{2(\delta_{\mathbf z}-\delta_{\mathbf 1})}.
\end{equation}
We first extend the scalar main term to complex marks. We will then
use polynomial interpolation to control the error on a complex polydisk.

Fix $B>2$ and allow $|z_i|\le B$. Denote the one-digit operator at
exponent $t$ with these weights by $T_{\mathbf z,t}$. For the
unweighted operator $T_{\infty,1}$ on the full alphabet, telescoping
gives the right eigenfunction $H_\infty(x)=(1+x)^{-1}$ at eigenvalue
one. The change of variables $y=1/(a+x)$ on each branch gives
Lebesgue measure as the left eigenmeasure. The derivative bounds
used in the scalar mean-zero contraction of Section~\ref{sec:real}
are summable here. Applying that argument to $T_{\infty,1}^2$
shows that one is a simple isolated eigenvalue of the square, hence
also of $T_{\infty,1}$.

In the $C^1$ operator norm, $T_{\mathbf z,1}-T_{\infty,1}$ is
$O_{B,J}(1/L)$ by summation of $a^{-2}$ over $a>L\min_i b_i$.
On a fixed small disk about $t=1$ the series
$\sum a^{-3/2}(1+\log a)^2$ bounds the operators and their first two
$t$-derivatives uniformly. Its tail bounds their differences from the
corresponding full-alphabet operators and tends to zero. Differentiating
the simple eigenvalue of $T_{\infty,t}$ at $t=1$ gives
$$
 \frac{2}{\log2}\int_0^1\frac{\log y}{1+y}\,dy
       =-\frac{\pi^2}{6\log2}.
$$

Split off the eigenspace of $T_{\infty,1}$ at one. On the
complementary space the corresponding block of $1-T_{\mathbf z,t}$
is invertible, with uniformly bounded inverse by the Neumann series
on a sufficiently small disk about $t=1$. Its scalar Schur complement
is $O_{B,J}(1/L)$ at $t=1$, and the derivative there tends to the
negative of the displayed derivative. Since the second derivative
is uniformly bounded, the linear term dominates the constant and
quadratic remainder on $|t-1|=C_{B,J}/L$ for $C_{B,J}$ sufficiently
large and then $X$ large. Rouch\'e's theorem gives a unique simple
root $t=\delta_{\mathbf z}=1+O_{B,J}(1/L)$ there. Uniqueness makes
the local holomorphic solutions agree throughout the polydisk.
With the normalizations $H_{\mathbf z}(0)=1$ and $\mu_{\mathbf z}(1)=1$,
the same block inverse gives
$$
 \|H_{\mathbf z}-H_\infty\|_{C^1}
 +\|\mu_{\mathbf z}-dx\|_{(C^1)^*}=O_{B,J}(1/L).
$$
For real marks in $[0,1]$ these are the original root and eigenvectors
by uniqueness. The simple eigenvalue derivative and \eqref{eq:res}
give a holomorphic extension of $c_R$. Since the shift in the root is
$O_{B,J}(1/L)$ and $L=\log X$, the functions $F_X$ are uniformly
bounded on each fixed polydisk for large $X$.

\subsection{The first correction}
Set $\alpha=6/\pi^2$, $I_0=\sum_i(z_i-1)(b_i^{-1}-c_i^{-1})$ and
$R_0(\mathbf z)=2\alpha I_0=\sum_i\lambda_i(z_i-1)$.
For $0<y<1$ let $w(y)$ be the weight assigned to
$\lfloor1/y\rfloor$. Integration over the digit intervals gives
\begin{equation}\label{eq:loss}
 \int_0^1(w-1)\,dy=\frac{I_0}L+O_{B,J}(L^{-2}),\quad
 \int_0^1(w-1)(-\log y)\,dy
       =\frac{I_0\log L}L+O_{B,J}(L^{-1}).
\end{equation}
Indeed, the union of the digit intervals with $b_iL<a\le c_iL$
has length
$1/(\lfloor b_iL\rfloor+1)-1/(\lfloor c_iL\rfloor+1)$, where the
last term is zero for an infinite endpoint. On writing
$-\log y=\log L-\log(Ly)$, the integral of $|\log(Ly)|$ over
$0<y\le1/(L\min_i b_i)$ is $O_J(1/L)$. The truncation beyond $X$
costs $O_B(1/X)$ and $O_B(L/X)$ in the two integrals, respectively.

Let $e=1-\delta_{\mathbf z}$. Integrate the one-digit eigenfunction
equation against Lebesgue measure and change variables on each branch.
Since the Jacobian leaves the factor $y^{-2e}$, we obtain
$$
 \int(1-w)H_{\mathbf z}\,dy
       =\int w(y)(y^{-2e}-1)H_{\mathbf z}(y)\,dy.
$$
On the support of $w-1$ we have $y\ll_J1/L$, whence
$H_{\mathbf z}(y)=1+O_{B,J}(1/L)$ by the normalization at zero
and the uniform $C^1$ bound. The left side is therefore
$-I_0/L+O_{B,J}(L^{-2})$. On the right, the coefficient of $2e$
in the expansion of $y^{-2e}-1$ is $-\log y$. Using
$\int_0^1(-\log y)H_\infty(y)\,dy=\pi^2/12$ and \eqref{eq:loss},
we obtain for the right side
$$
 2e\left(\frac{\pi^2}{12}+\frac{I_0\log L}L+O_{B,J}(L^{-1})\right)
        +O_{B,J}(|e|^2).
$$
Indeed, the Taylor remainder is bounded by a constant times
$|e|^2y^{-1/2}|\log y|^2$ for $|e|\le1/4$, and this bound is
integrable. Since $e=O_{B,J}(1/L)$, division by the coefficient
of $e$ and expansion of its reciprocal give
\begin{equation}\label{eq:delta}
 \delta_{\mathbf z}
 =1+\frac{\alpha I_0}{L}
       -\frac{2\alpha^2 I_0^2\log L}{L^2}+O_{B,J}(L^{-2}).
\end{equation}

The residue also contributes to the first correction. The eigenvalue
of the paired operator is the square of the one-digit eigenvalue.
Its negative derivative at the root in \eqref{eq:res} is therefore
$$
 a_{\delta_{\mathbf z}}=
 -\frac{2\mu_{\mathbf z}
    ((\partial_t T_{\mathbf z,t})_{t=\delta_{\mathbf z}}H_{\mathbf z})}
        {\mu_{\mathbf z}(H_{\mathbf z})}
 =\frac{\pi^2}{3\log2}+\frac{4 I_0\log L}{L\log2}
        +O_{B,J}(L^{-1}).
$$
For the second equality, retain the marked weights and replace the
eigenvectors by $H_\infty,dx$ and the exponent by one. The operator
bounds on the first two derivatives give an error $O_{B,J}(1/L)$.
After these replacements the integral in the numerator before
multiplication by $-2$ is $2\int_0^1 w(y)H_\infty(y)\log y\,dy$
by the branch change of variables. We can now use \eqref{eq:loss},
since $H_\infty(y)=1+O_J(1/L)$ on the support of $w-1$.
In this order of calculation the dual $C^1$ estimate is applied only
to a $C^1$ function, before the unbounded logarithm appears.

Since $\int H_\infty=\log2$ and $\int_0^1(1+x^2)^{-1}dx=\pi/4$,
the remaining factors in \eqref{eq:res} differ from their values for
the full alphabet by $O_{B,J}(1/L)$. Thus
$$
 c_R(\mathbf z)=c_{R,\infty}
  \left(1-\frac{2\alpha I_0\log L}L+O_{B,J}(L^{-1})\right),
 \quad c_{F,\infty}=\frac3{16},\quad c_{T,\infty}=\frac{3\log2}{\pi^2}.
$$
The subscripts $F$ and $T$ refer to the Frobenius and trace cutoffs.
The quadratic term in $I_0$ in \eqref{eq:delta} contributes
$-R_0(\mathbf z)^2(\log L)/L$ to the exponent after multiplication
by $2L$. Combining this with the contribution of $c_R$ gives
\begin{equation}\label{eq:analytic}
 F_X(\mathbf z)=e^{R_0(\mathbf z)}
 \left(1-(R_0(\mathbf z)+R_0(\mathbf z)^2)\frac{\log L}L\right)
      +O_{B,J}(L^{-1}).
\end{equation}

\subsection{Recovering the probabilities}
We use the power saving in \eqref{eq:pgf} for real marks to bound
the error on $|z_i|\le2$. This will allow us to extract coefficients
without a high-frequency estimate for complex digit weights.
Since $\prod a_i\le d_v\le X$ and every marked digit exceeds
$L\min_i b_i$, the degree of $G_X$ in each mark is at most
$n=\lceil2L/\log L\rceil$ for large $X$. Truncate the Taylor series
of $F_X$ at degree $n$ in each variable. The uniform bound on the
polydisk of radius $B$ and Cauchy's estimates bound the tail on the
polydisk of radius two by $O_{B,J}((2/B)^n)$.

Interpolate the difference between $G_X$ and the truncation on the
product grid with coordinates $j/n$, $0\le j\le n$. Each factor of
the numerator of a univariate Lagrange polynomial has modulus at most
three on $|z|\le2$. The sum of the absolute values of these polynomials
is therefore at most
$$
 \sum_{j=0}^n\frac{3^n n^n}{j!(n-j)!}\le(6e)^n ,
$$
where $e$ here denotes the base of the natural logarithm.
Using \eqref{eq:pgf} at the grid points and restoring the Taylor
tail gives, throughout the smaller polydisk,
$$
 |G_X-F_X|\ll_{B,J}(6e)^{hn}
       \left(X^{-\sigma}+(2/B)^n\right)+(2/B)^n .
$$
Choose $B>4(6e)^h$. Since $n=o(L)$, the term containing $X^{-\sigma}$
is exponentially small in $L$. The other terms are $O_{B,J}(2^{-n})$,
hence $o(L^{-1})$ because $n/\log L\to\infty$.

The coefficient of $\mathbf z^{\mathbf n}$ in $e^{R_0}$ is
$p(\mathbf n)$. Multiplication by $R_0$ or $R_0^2$ gives, respectively,
$(s-\Lambda)p(\mathbf n)$ and $((s-\Lambda)^2-s)p(\mathbf n)$.
Indeed, these are the first two derivatives at $u=1$ of
$u^s e^{(1-u)\Lambda}p(\mathbf n)$, the corresponding coefficient
in $e^{uR_0}$. Cauchy's formula on $|z_i|=2$ bounds the coefficient
of the combined error in \eqref{eq:analytic} by $O_J(2^{-s}/L)$,
proving \eqref{eq:prob}. The errors sum to $O_J(1/L)$ since
$\sum_{\mathbf n}2^{-\sum n_i}=2^h$. Under the independent Poisson law
the sum of the counts is Poisson of mean $\Lambda$, so taking half the
sum of the absolute differences gives the total variation formula.
Zero occurrences in the single interval $(c,\infty)$ give the law
of the largest digit.

For reciprocal classes under the trace cutoff, each occurrence in
a palindromic half-word contributes twice to the full word. The
half-word has cutoff $\sqrt X$, so the interval $J_i$ on the scale
$\log X$ becomes $2J_i$ on the scale $\log\sqrt X$. Its Poisson
mean is thus $\lambda_i/2$. By Theorem~\ref{thm:recip} with marks
$z_i$, the half-word carries the marks $z_i^2$, so the limiting
counts have the law of $(2Z_i)_{i=1}^h$ for independent Poisson
variables $Z_i$ of means $\lambda_i/2$.
The limiting distribution function of the largest digit divided by
$\log X$ is $\exp(-6/(\pi^2c))$ at $c>0$. The same limits hold when
$D_1$ is required to be squarefree, since the local factor for the
half-word cancels in the ratio. With no digit restriction we
may truncate the half-word alphabet at $\lfloor\sqrt X\rfloor$.
Its root is $1+O(X^{-1/2})$, so the leading constant in the
reciprocal count is $2c_{F,\infty}=3/8$, in agreement with \cite{Sar}.

\Needspace{32\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small

\bibitem{BS} S. Baker and T. Sahlsten, Spectral gaps and Fourier dimension
for self-conformal sets with overlaps, arXiv:~2306.01389v1.

\vspace{-0.3cm}

\bibitem{BK2} J. Bourgain and A. Kontorovich, Beyond expansion II:
Low-lying fundamental geodesics, J. Eur. Math. Soc. (JEMS)
\textbf{19} (2017), 1331--1359.

\vspace{-0.3cm}

\bibitem{BK3} J. Bourgain and A. Kontorovich, Beyond expansion, III:
Reciprocal geodesics, Duke Math. J. \textbf{168} (2019), 3413--3435.

\vspace{-0.3cm}

\bibitem{BV} J. Bourgain and P.~P. Varj\'u, Expansion in
$\mathrm{SL}_d(\Z/q\Z)$, $q$ arbitrary, Invent. Math.
\textbf{188} (2012), 151--173.

\vspace{-0.3cm}

\bibitem{DFSU} T. Das, L. Fishman, D. Simmons and M. Urba\'nski,
Hausdorff dimensions of perturbations of a conformal iterated function
system via thermodynamic formalism, Selecta Math. (N.S.) \textbf{29} (2023),
Paper No. 19, 56 pp.

\vspace{-0.3cm}

\bibitem{Dol} D. Dolgopyat, On decay of correlations in Anosov flows,
Ann. of Math. (2) \textbf{147} (1998), 357--390.

\vspace{-0.3cm}

\bibitem{Hein} L. Heinrich, Poisson approximation for the number of
large digits of inhomogeneous $f$-expansions, Monatsh. Math.
\textbf{124} (1997), 237--253.

\vspace{-0.3cm}

\bibitem{Hen91} D. Hensley, The largest digit in the continued fraction
expansion of a rational number, Pacific J. Math. \textbf{151} (1991), 237--255.

\vspace{-0.3cm}

\bibitem{Hen92} D. Hensley, Continued fraction Cantor sets, Hausdorff
dimension, and functional analysis, J. Number Theory \textbf{40} (1992),
336--358.

\vspace{-0.3cm}

\bibitem{Kad} S. Kadyrov, Congruence images of continued-fraction
semigroups and trace residues, Int. J. Number Theory, published
online (2026).

\vspace{-0.3cm}

\bibitem{MOW} M. Magee, H. Oh and D. Winter, Uniform congruence
counting for Schottky semigroups in $\SL(\Z)$, with an appendix by
J. Bourgain, A. Kontorovich and M. Magee, J. Reine Angew. Math.
\textbf{753} (2019), 89--135.

\vspace{-0.3cm}

\bibitem{Naud} F. Naud, Expanding maps on Cantor sets and analytic
continuation of zeta functions, Ann. Sci. \'Ecole Norm. Sup. (4)
\textbf{38} (2005), 116--153.

\vspace{-0.3cm}

\bibitem{Sar} P. Sarnak, Reciprocal geodesics, in \textit{Analytic number
theory}, Clay Math. Proc., 7, American Mathematical Society, Providence,
RI, 2007, 217--237.
\end{thebibliography}
\end{document}